\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype}
\usepackage[a4paper,textwidth=151mm,textheight=231mm,centering]{geometry}
\usepackage{xcolor,enumitem,needspace}
\setlist{itemsep=1pt,topsep=4pt,leftmargin=2em}

\usepackage{etoolbox}
\setlist[enumerate]{label=\textup{(\arabic*)}}
\definecolor{ink}{HTML}{174965}
\usepackage[colorlinks,allcolors=ink]{hyperref}

\date{{\large Márton Hraboczki}\\[3pt]December 31, 2026}
\makeatletter
\def\@maketitle{%
  \thispagestyle{plain}
  \begingroup\centering
  {\fontsize{17}{21}\selectfont\bfseries\@title\par}
  \vskip 9pt
  {\normalsize\@date\par}
  \endgroup\vskip 14pt}
\def\ps@paper{\ps@plain
  \def\@evenhead{\normalfont\scriptsize\hfil\leftmark{}{}\hfil}%
  \def\@oddhead{\normalfont\scriptsize\hfil\rightmark{}{}\hfil}%
  \let\@mkboth\markboth}
\def\l@section{\@tocline{1}{0pt}{1pc}{2.25em}{}}
\renewcommand{\tocsection}[3]{%
  \makebox[1.45em][r]{\@ifnotempty{#2}{#2.}}\hspace{.8em}#3}
\renewcommand{\@secnumfont}{\bfseries}
\renewcommand{\section}{\@startsection{section}{1}{\z@}
  {-31pt plus -4pt minus -3pt}{12pt plus 2pt}
  {\normalfont\fontsize{14.8}{18}\selectfont\bfseries\raggedright}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}
  {-24pt plus -3pt minus -2pt}{8pt}
  {\normalfont\fontsize{13}{16}\selectfont\bfseries\raggedright}}
\makeatother
\newenvironment{summarytext}
  {\par\begingroup\leftskip=1em\rightskip=1em
   \noindent\textbf{Abstract}\par\nobreak\vspace{4pt}\noindent\ignorespaces}
  {\par\vspace{11pt}\noindent\normalsize\textbf{AI disclosure}\par\nobreak\vspace{3pt}
   \noindent \AIStatement\par\endgroup}
\newtheoremstyle{result}{12pt}{7pt}{\itshape}{}{\bfseries}{}{\newline}{\thmname{#1}\thmnumber{ #2}\thmnote{\hspace{.8em}\bfseries #3}}
\newtheoremstyle{concept}{12pt}{7pt}{\normalfont}{}{\bfseries}{}{\newline}{\thmname{#1}\thmnumber{ #2}\thmnote{\hspace{.8em}\bfseries #3}}
\theoremstyle{result}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{concept}
\newtheorem{defn}[thm]{Definition}

\theoremstyle{result}
\newtheorem{main}{Theorem}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\newcommand{\res}{\mathbin{\upharpoonright}}
\newcommand{\cf}{\operatorname{cf}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\ZFC}{\mathsf{ZFC}}
\allowdisplaybreaks
\pretocmd{\section}{\Needspace{10\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{9\baselineskip}}{}{}
\AtBeginEnvironment{thebibliography}{\raggedright}
\newcommand{\markresult}[1]{\BeforeBeginEnvironment{#1}{\Needspace{5.7\baselineskip}}}
\forcsvlist{\markresult}{defn,lem,thm,prop,cor,ques,rem,main}
\BeforeBeginEnvironment{proof}{\Needspace{4.4\baselineskip}}

\newcommand{\dom}{\operatorname{dom}}

\newcommand{\otp}{\operatorname{otp}}
\newcommand{\AIStatement}{GPT-6.3 was used in developing the proofs and the manuscript. Claude was used to review an earlier version, and the argument for Proposition~\ref{p:optimal} comes from that review.}
\newcommand{\metadata}[2]{%
\begingroup\small\leftskip=1em\rightskip=1em
\par\addvspace{11pt}\noindent\textit{MSC 2020.} #1\par
\smallskip\noindent\textit{Keywords.} #2\par
\endgroup}
\newcommand{\frontcontents}{%
\pdfbookmark[1]{Contents}{contents}
\begingroup\fontsize{10}{11.4}\selectfont
\hypersetup{linkcolor=black}\tableofcontents\endgroup
\clearpage}
\newcommand{\step}[1]{\par\Needspace{3.1\baselineskip}\addvspace{5pt}%
\noindent\emph{#1.}\enspace\ignorespaces}
\hypersetup{bookmarksdepth=2,bookmarksopen=true,bookmarksopenlevel=1,
pdflang={en}}
\newcommand{\B}{\mathcal B}
\newcommand{\Tr}{\mathcal T}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\proj}{\operatorname{proj}}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\LN}{Luzin--Novikov}
\newcommand{\FM}{Feldman--Moore}
\hypersetup{pdftitle={Uniform ranks and the Luzin-Novikov theorem at a singular cardinal},
 pdfsubject={Generalized descriptive set theory at singular cardinals of countable cofinality},
 pdfkeywords={Luzin-Novikov theorem, small sections, uniformization, analytic sets, Feldman-Moore theorem}}
\begin{document}
\title[Uniform ranks and the \LN{} theorem]{Uniform ranks and the \LN{} theorem\\at a singular cardinal}
\maketitle
\markboth{Uniform ranks and the \LN{} theorem}{Uniform ranks and the \LN{} theorem}

\begin{summarytext}
Dimonte and Motto Ros conjectured an extension of the \LN{} theorem to
relations with sections of size at most $\lambda$ at an uncountable
strong limit cardinal $\lambda$ of countable cofinality. We prove that
for every cardinal $1\le\mu\le\lambda$, a $\lambda$-Borel relation
on standard $\lambda$-Borel spaces with vertical sections of size
at most $\mu$ is a disjoint union of at most $\mu$ graphs of partial
$\lambda$-Borel functions with $\lambda$-Borel domains. For analytic
relations, the restriction to any analytic set of inputs where the
bound holds has a Borel enlargement with the same bound everywhere. We bound
a splitting derivative by recording its labels in stages and show
that the deletion time is a coanalytic rank. For infinite $\mu$ the
corresponding \FM{} representation uses a group of size at most $\mu$.
\end{summarytext}
\metadata{Primary 03E15. Secondary 03E02, 03E04.}
{Singular cardinals, Borel uniformization, small sections,
\LN{} theorem, \FM{} theorem.}
\frontcontents

\section{Introduction}

How many Borel functions are needed to list a family of sets?
If $A\subseteq X\times Y$ is Borel, its vertical sections
$A_x=\{y:(x,y)\in A\}$ give an immediate lower bound. In classical
descriptive set theory the \LN{} theorem attains this bound for
countably infinite sections and, more generally, gives a countable
list whenever the sections are countable
\cite[Theorem 18.10]{Kechris}. At a singular cardinal $\lambda$ of
countable cofinality the natural analogue would allow the section
size, the length of the list and the number of sets in a Borel union
all to reach $\lambda$.

Dimonte and Motto Ros proved the countable and compact cases and
conjectured analogous results for sections of size at most $\lambda$
\cite[Theorems 6.1.7, 6.1.14, 6.1.15 and the discussion following
Corollary 6.1.20, pp.~92--93]{DMR}. One obstacle is that the Borel
operations in this setting admit unions considerably larger than
those controlled by the usual Baire category theorem. A second is
a cardinal arithmetic obstruction to recording the witnesses in a
tree argument. There are already more than $\lambda$ sequences of length
$\omega$ with entries below $\lambda$.

Throughout the paper we work in $\ZFC$ and assume
\begin{equation}\label{eq:hyp}
      \omega=\cf(\lambda)<\lambda,\qquad
      2^\rho<\lambda\quad(\rho<\lambda).
\end{equation}
Equivalently, for this cofinality one may assume $2^{<\lambda}=\lambda$.
Indeed $2^\rho=\lambda$ for an infinite $\rho<\lambda$ would contradict
K\"onig's theorem. The word Borel always refers to $\lambda$-Borel
sets, with unions of at most $\lambda$ members. Definitions and
coding conventions are given in Section~\ref{s:codes}.

\begin{main}[Small sections]\label{a:LN}
Let $X,Y$ be standard $\lambda$-Borel spaces, let $A\subseteq X\times Y$
be Borel and let $1\le\mu\le\lambda$ be a cardinal. If $|A_x|\le\mu$
for every $x$, there are Borel sets $D_i\subseteq X$ and Borel maps
$f_i:D_i\to Y$, $i<\mu$, such that
\[
                        A=\bigsqcup_{i<\mu}\Gr(f_i).
\]
In particular $\proj_X A$ is Borel. On this projection there are
$\mu$ total Borel maps enumerating the sections with repetitions
allowed, and there is a Borel uniformization.
\end{main}

The number of graphs is best possible, as a single section of size
$\mu$ shows. More generally, if the sizes have supremum $\mu$
then fewer than $\mu$ graphs will not suffice, even when the
supremum is never attained. The proof does not impose a cardinality
bound on the witnesses for a given output.

\begin{main}[Local Borel enlargement]\label{a:hull}
Let $A\subseteq X\times Y$ and $H\subseteq X$ be analytic.
Suppose $|A_x|\le\mu$ for all $x\in H$, where $1\le\mu\le\lambda$.
There is a Borel $G\subseteq X\times Y$ satisfying
\[
             A\cap(H\times Y)\subseteq G,\qquad
             |G_x|\le\mu\quad(x\in X).
\]
It is a disjoint union of at most $\mu$ partial Borel graphs with
Borel domains. If $A$ is Borel, one may require $G\subseteq A$.
\end{main}

Even when $\mu=1$, exactness on $H$ can fail for analytic $A$.
Take $H=X$ and $A=D\times\{y_0\}$ for an analytic non-Borel set
$D$. A Borel list with no extra values would make $D$ Borel.
We give the diagonal example needed here in Section~\ref{s:sharp}.

\begin{main}[Orbit representation]\label{a:FM}
Let $\omega\le\mu\le\lambda$ be an infinite cardinal. An equivalence
relation on a standard $\lambda$-Borel space is Borel with all classes
of size at most $\mu$ if and only if it is the orbit relation of
a Borel action of a discrete group of size at most $\mu$. One may
take the free product of $\mu$ groups of order two.
\end{main}

This extends the classical \FM{} theorem \cite[Theorem 1]{FM} in the direction
of \cite[Theorems 6.1.10 and 6.1.17]{DMR}. Motto Ros
\cite[slides 17--18]{MR} reports work in progress on the orbit problem
for classes of size at most $\lambda$. The proof here derives the
representation from Theorem~\ref{a:LN}, with the same infinite bound
at every cardinal up to $\lambda$. We make no priority claim for the
orbit result.

\subsection{The role of the rank}

Consider a closed set of triples $(x,y,z)$ presenting an analytic
relation on $(x,y)$. For a fixed $x$, a finite pair $(u,v)$ of
approximations to $(y,z)$ can be extended in many ways merely by
varying $v$. Accordingly, the derivative counts distinct extensions
of the \emph{output} $u$ alone. If a node is deleted, all the output
levels above it at that stage have size bounded by a single cardinal
less than $\lambda$. The branches passing through such a node can
then be read by a short list of choices.

The central point is uniformity in $x$. To produce one Borel list
we need to bound the deletion stages by a single ordinal below
$\lambda^+$. In Theorem~\ref{t:bound} we do this on any analytic
set of inputs with small sections. A literal record of all the
choices at just one splitting could require more than $\lambda$
nodes. Instead, we first record for each label a natural number
telling us when its value will be shown. An infinite branch through
these records would determine a genuine system of splittings,
although no single finite record need show a whole level of labels.
Section~\ref{s:read} turns the bound into graphs. Sections~\ref{s:sharp}
and~\ref{s:orbit} compare individual deletion stages and give applications.
In particular Theorem~\ref{t:norm} identifies the deletion stage
itself as a coanalytic rank. The last
section separates bounds on the outputs from bounds on the ranks
of existential witnesses.

\section{Spaces and witness codes}\label{s:codes}

A $\lambda$-Polish space is a completely metrizable space of weight
at most $\lambda$. Its Borel sets form the least family containing
the opens and closed under complements and unions of at most
$\lambda$ sets. A standard $\lambda$-Borel space is a measurable
space isomorphic to such a Borel space \cite[Definition 5.4.4]{DMR}. We use the product Borel
structure on finite products. This agrees with the Borel structure
of the product topology, by the bound on the sizes of bases. Write
\[
                         \B={}^{\omega}\lambda
\]
with each factor discrete, and write $N_s$ for the cylinder determined
by a finite string $s$. On powers of $\B$ a set is analytic if it
is the projection of a closed set with an additional $\B$ coordinate.
Its complement is then called coanalytic.

\begin{lem}[Coding standard spaces]\label{l:codes}
Every standard $\lambda$-Borel space is Borel isomorphic to a Borel
subspace of $\B$. A Borel map between such subspaces has a Borel graph.
\end{lem}
\begin{proof}
For a nonempty presentation choose a complete metric $d$ and a
dense family $(d_\xi)_{\xi<\lambda}$, allowing repetitions. Send $y$
to the sequence whose $n$th entry is the least $\xi$ with
$d(y,d_\xi)<2^{-n}$. Each coordinate test uses at most $\lambda$
Borel operations, so the map is Borel. On the Borel set of codes
giving Cauchy sequences the limit map is Borel. For an open set with
nonempty complement, membership of the limit means that eventually
the terms have distance greater than some fixed positive rational
from the complement. The image consists exactly of those Cauchy
codes which agree with the code of their limit, a Borel test.
This also gives the inverse. The empty space is immediate. Equality
of all output digits is a Borel test, giving the graph assertion.
\end{proof}

After these identifications an analytic set on a standard space
means a set with analytic image in the ambient power of $\B$.
For nonempty subsets of $\B$ the closed projection definition agrees
with being a continuous image of $\B$. Indeed, a continuous map has
closed graph, and a nonempty closed subset of a finite power of $\B$
is a continuous retract of that power. At the first prefix admitting
no extension into the set, choose a fixed branch through the preceding
prefix. On the closed set use the identity. Interleaving digits
identifies the power with $\B$.

\begin{lem}[Simultaneous witnesses]\label{l:array}
For any nonempty $I$ of size at most $\lambda$ there is a continuous
surjection $\B\to\B^I$ for the product topology. Analytic sets are
closed under projections, Borel substitutions, and unions and
intersections of at most $\lambda$ sets. Every Borel set is analytic.
In particular the definition is independent of the chosen Borel codes.
\end{lem}
\begin{proof}
Fix infinite cardinals $b_0<b_1<\cdots$ cofinal in $\lambda$.
The elementary estimate
\begin{equation}\label{eq:menus}
          \rho^\tau\le 2^{\rho\cdot\tau}<\lambda
                 \qquad(\omega\le\rho,\tau<\lambda)
\end{equation}
will be used repeatedly, with finite cases included by enlarging
the cardinals. Number the entries of an array of $\lambda$ points
of $\B$ by $\lambda$ using a bijection with $\lambda\times\omega$.
In round $n$ use two input digits to specify maps
\[
                      d_n:b_n\to\omega,\qquad v_n:b_n\to b_n .
\]
Surjective decodings exist by \eqref{eq:menus}. At entry $\xi$ let
$m$ be least with $\xi<b_m$ and read the value
$v_{m+d_m(\xi)}(\xi)$. Each entry is locally determined by finitely
many digits. Given any prescribed array, choose the delay of each
entry large enough to put its value in range, then fill in the second
maps. These instructions are compatible because distinct entries
have distinct indices. Projection gives the assertion for smaller $I$.

To intersect analytic sets, pull their closed witness conditions
back along the coordinate maps of this surjection and take the
intersection. Choice supplies simultaneous witnesses. To take a
union, put the index of the chosen closed set in the first digit.
The pieces belong to disjoint clopen slices indexed by a discrete
factor, so their union is closed in the space of witnesses and inputs.
Projection closure follows by interleaving. Closed sets are analytic
and so are open sets by the basis bound. The sets which together
with their complements are analytic are now closed under the Borel
operations. Finally, intersecting with Borel graphs and projecting
gives both Borel substitutions and invariance under Borel isomorphisms.
\end{proof}

We will also code families of $\lambda$ many individual bits. In this
case partition the index set into countably many pieces of size less
than $\lambda$ and code the bits on each piece by one digit, using
\eqref{eq:hyp}. This gives a closed space of codes in $\B$ with
continuous individual bit tests. In Section~\ref{s:sharp} the choice
of the pieces will matter for continuity of a reduction.

\section{A uniform bound for splitting}\label{s:bound}

Fix a closed $F\subseteq\B^3$ and put
\[
 A=\{(x,y):(\exists z)\ (x,y,z)\in F\}.
\]
Let $T$ consist of all simultaneous finite prefixes of members of
$F$, so $[T]=F$. A \emph{label} is a pair $t=(u,v)$ of strings of
the same finite length $|t|$. Its output is $u$. Order labels by
simultaneous extension, written $\preceq$. The tree at input $x$ is
\[
 T_x=\{(u,v):(x\res |u|,u,v)\in T\}.
\]
In general $T_x$ contains labels which have no infinite extension
at $x$. This is important even when $F$ is a graph.

\begin{defn}[Output derivative]\label{d:der}
Fix strictly increasing uncountable regular cardinals
$\kappa_n$ cofinal in $\lambda$, for example successor cardinals.
For a subtree $S$ of the labels, $t\in S$ and $m>|t|$ put
\[
 U(S,t,m)=\{u\in{}^m\lambda:(\exists v)\ t\preceq(u,v)\in S\}.
\]
Define
\[
 DS=\{t\in S:(\forall n<\omega)(\exists m>|t|)
                          \ |U(S,t,m)|\ge\kappa_n\}.
\]
Set $S_x^0=T_x$, $S_x^{\alpha+1}=DS_x^\alpha$ and take intersections
at limit stages. Write
\[
 E_\alpha=\{x:S_x^\alpha=\varnothing\},\qquad
 E=\{x:|A_x|\le\lambda\}.
\]
\end{defn}

The derivative is downward closed since a shorter label admits all
the extensions counted above a longer one. Each individual iteration
stabilizes before $\lambda^+$, as there are at most $\lambda$ labels
to delete. The stage of stabilization could a priori depend without
bound on the input.

\begin{lem}\label{l:tests}
For each label $t$ and each $\alpha<\lambda^+$ the test
$t\in S_x^\alpha$ is Borel in $x$. In particular $E_\alpha$ is Borel.
\end{lem}
\begin{proof}
The initial test is clopen. At a successor stage first test the
existence of $v$ for each possible output $u$, a union of at most
$\lambda$ tests. Number the strings of length $m>0$ bijectively
by $\lambda$. A set of indices has size at least $\kappa_n$ if and
only if it contains $\kappa_n$ indices below some $b_j$ from
Lemma~\ref{l:array}. This uses the uncountable regularity of
$\kappa_n$. For each $j$ test inclusion of the possible
$\kappa_n$-subsets of $b_j$. There are at most $2^{b_j}<\lambda$
such subsets. Limit stages below $\lambda^+$ take at most $\lambda$
intersections. Emptiness is the absence of the empty label.
\end{proof}

\subsection{Splitting systems and the size of a section}

For $d<\omega$ put $P_d=\prod_{i<d}\kappa_i$ and
$P_{\le d}=\bigcup_{j\le d}P_j$, regarding the empty product as
the singleton containing the empty sequence. A \emph{system of
depth $d$} at $x$ assigns a label $t_a\in T_x$ to each address
$a\in P_{\le d}$. The root may be any label. Children strictly
extend their parent and siblings have pairwise incomparable outputs.
An infinite system has these properties at all finite depths.

\begin{lem}\label{l:point}
The following are equivalent for each $x$.
\begin{enumerate}
\item $|A_x|>\lambda$.
\item The stable remainder of $T_x$ under $D$ is nonempty.
\item There is an infinite system at $x$.
\end{enumerate}
Consequently $E$ is coanalytic and
$E=\bigcup_{\alpha<\lambda^+}E_\alpha$.
\end{lem}
\begin{proof}
A nonempty stable remainder yields a system recursively. At depth $d$
choose $\kappa_d$ extensions of each terminal label at a common
longer length for that parent, with distinct outputs. Conversely,
given an infinite system, take unions of labels along each path.
The lengths increase strictly, so closedness gives a point of $F$
and the sibling condition separates the outputs. Thus
$\prod_{i<\omega}\kappa_i$ injects into $A_x$. This product has size
greater than $\lambda$. Given a purported list of length $\lambda$,
choose the $i$th digit for $i>0$ to avoid its values on the first
$\kappa_{i-1}$ rows. Every row is missed.

It remains to show that extinction implies smallness. For each
$(x,y,z)\in F$ let $\alpha+1$ be the least deletion stage along the
branch $(y,z)$. Deletion first occurs at a successor since limits are
intersections. Take a label $t$ on the branch deleted at this stage.
All longer labels on the branch still belong to $S_x^\alpha$.
For some $n$ we have
\begin{equation}\label{eq:narrow}
     |U(S_x^\alpha,t,m)|<\kappa_n\quad\text{for all }m>|t|.
\end{equation}
For fixed $t,\alpha,n$, at most $\kappa_n^\omega<\lambda$ outputs
can be read from these levels. Each deleted label has a unique
deletion stage. Thus at most $\lambda$ labels and countably many
choices of $n$ suffice, proving $|A_x|\le\lambda$.

Finally existence of an infinite system is analytic. The addresses
form a set of size $\lambda$. Give the labels the discrete topology
and use Lemma~\ref{l:array} to read a label at every address from one
witness. A failure of membership in $T_x$, of strict extension, or
of a sibling comparison is detected by finitely many labels and
finitely many digits of $x$. The simultaneous requirements therefore
define a closed set before projection.
\end{proof}

\subsection{One tree for an analytic set of inputs}

\begin{thm}[Local boundedness]\label{t:bound}
For every analytic $H\subseteq\B$,
\[
        H\subseteq E
  \quad\Longleftrightarrow\quad
        (\exists\gamma<\lambda^+)\ H\subseteq E_\gamma .
\]
\end{thm}

The difficulty is that $P_{\le d}$ can be infinite even for $d=1$.
Listing the label at every address of a finite-depth system could
produce more than $\lambda$ records. The following proof uses a
smaller record which preserves the direction of extension. The rank
comparison only needs this direction.

\begin{proof}
Assume $H\subseteq E$. Write $H$ as the projection of a closed
$C\subseteq\B^2$. Fix an injection $c$ of the set of labels into
$\lambda$. Call the least $j$ with $c(t)<b_j$ the \emph{tag} of $t$.

\step{Records}
For $(x,w)\in C$ and a system of depth $d$ at $x$, record
$x\res d,w\res d$, the tag of every $t_a$ for $a\in P_{\le d}$,
and the actual code $c(t_a)$ wherever the tag is at most $d$.
Keep precisely the records obtained this way. For example, a label
first occurring at depth one with tag three is represented at depths
one and two only by its tag. At depth three its code must appear,
and it remains visible at all later depths.

To pass to the predecessor of a record at depth $d>0$, drop the
last level, shorten the two prefixes and hide the codes of tag $d$
on the retained levels. Their tags remain. This is the record of
the restricted system, independently of the realization chosen.
Put one common predecessor $*$ below all depth-zero records and
call the resulting tree $\Tr$. Each $P_{\le d}$ has size less than
$\lambda$. Apart from the two finite prefixes, all entries at
depth $d$ use an alphabet of size at most $b_d+\aleph_0$.
By \eqref{eq:menus} there are at most $\lambda$ records in all.

\step{Well-foundedness}
An infinite branch would yield $(x,w)\in C$ by closedness.
At each address $a$ the tag $j$ is permanent once introduced.
The label is visible by depth $\max\{|a|,j\}$, and its displayed
code never changes. To check $t_a\in T_x$, take a record deep enough
to display the label and to include the first $|t_a|$ digits of $x$.
Any realization of this record witnesses the test. The same argument
for each pair of labels verifies extension and sibling incompatibility.
Although different records may be realized by different systems,
these finite tests all hold of the recovered labels. They give an
infinite system at $x\in H$, contradicting Lemma~\ref{l:point}.

\step{Rank comparison}
Give leaves rank zero and take the supremum of the ranks of immediate
successors plus one at each node, with the addition taken before the
supremum. The root rank $\gamma$ is below $\lambda^+$ by regularity
and $|\Tr|\le\lambda$. For any full realization of a record $r$
at depth $d$ we claim
\begin{equation}\label{eq:rank}
          (\forall a\in P_d)\ t_a\in S_x^\alpha
                     \quad\Longrightarrow\quad \rk_{\Tr}(r)\ge\alpha.
\end{equation}
Induct on $\alpha$. Zero and limits are immediate. For
$\alpha=\beta+1$ choose, above each terminal label, $\kappa_d$
extensions in $S_x^\beta$ at a common length for that label, with
distinct outputs. Use the same input and the same witness $w$.
These choices extend the system by a level. The new record has
predecessor exactly $r$ and rank at least $\beta$ by induction.
This proves \eqref{eq:rank}.

A label in $S_x^\gamma$ for $x\in H$ could serve as a depth-zero
system using a witness to $x\in H$. Its record would have rank at
least $\gamma$ while being an immediate successor of $*$. This is
impossible. The converse follows from Lemma~\ref{l:point}.
\end{proof}

\section{Reading the outputs}\label{s:read}

There are two distinct choices to make. We first read candidates
from the narrow levels in \eqref{eq:narrow}. Some candidates need
not be genuine outputs, since the finite witnesses used at different
levels may be incompatible. For Borel relations one can test the
candidates directly. Analytic relations require a separation argument
to keep the original bound.

\begin{lem}[Positions in a varying list]\label{l:list}
Suppose $I$ is an ordinal of size at most $\lambda$, $D_x\subseteq I$,
and each membership test is Borel in $x$. For every $\xi\le I$ and
$\beta<\lambda^+$ the test $\otp(D_x\cap\xi)=\beta$ is Borel.
\end{lem}
\begin{proof}
Induct on $\beta$ for the inequality $\otp(D_x\cap\xi)\ge\beta$,
simultaneously for all $\xi$. At a successor $\beta+1$ ask for
some $\eta<\xi$ belonging to $D_x$ with
$\otp(D_x\cap\eta)\ge\beta$. At a limit take an intersection.
All the operations have size at most $\lambda$. Subtract the next
inequality to obtain equality.
\end{proof}

\begin{prop}[A list of candidates]\label{p:list}
If $A\subseteq X\times Y$ is analytic and $|A_x|\le\lambda$ on
an analytic $H\subseteq X$, then $A\cap(H\times Y)$ is contained in
a union of at most $\lambda$ pairwise disjoint partial Borel graphs
with Borel domains.
\end{prop}
\begin{proof}
Use Lemma~\ref{l:codes} and present the coded relation by a closed
set in $\B^3$. Take $\gamma$ from Theorem~\ref{t:bound} for the
coded $H$. For every $\alpha<\gamma$, label $t$, and $n<\omega$,
restrict attention to inputs with $t\in S_x^\alpha$ satisfying
\eqref{eq:narrow}. This is Borel by the level tests of
Lemma~\ref{l:tests}. At each length $m>|t|$ list the distinct output
strings in $U(S_x^\alpha,t,m)$ in order of a fixed numbering by
$\lambda$. Each list has order type less than $\kappa_n$, since
$\kappa_n$ is an initial ordinal.

For $h\in{}^\omega\kappa_n$ read the string in position $h(i)$
at length $|t|+1+i$, starting with position zero. Require every
choice to exist, the strings to extend one another, and their union
to be in the code for $Y$. Lemma~\ref{l:list} makes each position
test Borel. Hence the domain is Borel, and the union gives a Borel
function there since the inverse image of each cylinder is Borel.
Restrict to the code for $X$ and decode. There are at most $\lambda$ choices of
$(\alpha,t,n,h)$ by \eqref{eq:menus}.

Given an actual output on $H$, take a witnessing branch and the
least deletion stage along it, as in Lemma~\ref{l:point}. All later
output prefixes are on the lists for this one $t,\alpha,n$, and
their positions give a permitted $h$. Hence the graphs cover all
required pairs. Index the functions by $\lambda$, padding with empty
domains, and keep a value only at its first occurrence at that input.
The removed domains are Borel by pairwise equality tests.
\end{proof}

\begin{lem}[Reindexing]\label{l:compress}
A union of at most $\lambda$ disjoint partial Borel graphs on Borel
domains with at most $\mu$ values at each input can be written as
a disjoint union of at most $\mu$ such graphs.
\end{lem}
\begin{proof}
Write $D_x\subseteq\lambda$ for the active indices. Its order type
$\beta$ has cardinality at most $\mu$. For each possible $\beta\le
\lambda$ choose an injection $e_\beta:\beta\to\mu$. Assign the
value at index $i\in D_x$ to position
$e_\beta(\otp(D_x\cap i))$. By Lemma~\ref{l:list} each of the tests
on $\beta,i$ and the position in $D_x$ is Borel. There are at most
$\lambda$ triples to consider, so each new domain and every inverse
image of a Borel set are Borel. The injections preserve distinctness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{a:LN}]
Apply Proposition~\ref{p:list} with $H=X$. Restrict each candidate
$g$ to the Borel set of $x$ in its domain with $(x,g(x))\in A$.
The resulting graphs are disjoint and exhaust $A$.
Lemma~\ref{l:compress} gives the required number of graphs.
Their domains have Borel union $\proj_X A$. On that union take the
first defined value, a Borel selection by the index bound. Use it
on each missing part of the list to obtain the total enumerating maps.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{a:hull}]
Let $A'=A\cap(H\times Y)$ and take the disjoint candidates $g_i$,
$i<\lambda$, of Proposition~\ref{p:list}. On $\dom(g_i)$ put
\[
                 D_i=\{x:(x,g_i(x))\in A'\}.
\]
The sets $D_i$ are analytic. For $\mu=\lambda$ the candidate graphs
already suffice. Otherwise put $\rho=\mu^+$ for $\mu$ infinite and
$\rho=\mu+1$ for $\mu$ finite. Consider the family
\[
                \mathcal J=\bigcup_{j<\omega}[b_j]^\rho .
\]
It has size at most $\lambda$ by \eqref{eq:hyp}. For each
$J\in\mathcal J$ the intersection of the $D_i$ for $i\in J$ is
empty by disjointness and the bound on $A'$. Generalized Novikov
separation \cite[Theorem 5.5.2]{DMR} gives Borel supersets
$B_i^J\supseteq D_i$ for $i\in J$ with empty intersection. We apply
the theorem in the ambient $\lambda$-Polish space, padding the
sequence by the full space and restricting back to $X$.

Restrict $g_i$ to the intersection of its domain with all $B_i^J$
for $J\ni i$. No required pair is lost. If more than $\mu$ indices
survived at one input, some $b_j$ would contain $\rho$ of them, by
regularity of the uncountable successor $\rho$ in the infinite case
and by finiteness otherwise. This contradicts the choice for that
$J$. Take the union of the restricted graphs. For Borel $A$ intersect
with $A$ as well. Apply Lemma~\ref{l:compress}.
\end{proof}

\section{Sharpness and comparison of the ranks}\label{s:sharp}

Two kinds of uniformity must be distinguished. For a fixed presentation
each analytic subset of the small-section locus has a bound of its own.
The entire locus may be unbounded. Even when all
sections are small, there is no bound working for every presentation.

\subsection{Comparison of individual deletion stages}

The proof using records of finite depth gives a uniform bound on the
chosen analytic set without identifying the least stage of extinction. We now compare the actual stages. The
argument is a form of stage comparison for monotone induction, as in
Moschovakis \cite{Mos}. The point here is to express the comparisons
by a Borel test on two tables of size $\lambda$.

\begin{thm}[The deletion rank]\label{t:norm}
On $E$ let $\rho(x)=\min\{\alpha:S_x^\alpha=\varnothing\}$.
Then $\rho$ is a $\lambda$-coanalytic rank in the sense of
\cite[Section 6.2, p.~94]{DMR}. More precisely, there are an analytic
relation $P$ and a coanalytic relation $Q$ such that for every
$y\in E$ and arbitrary $x$,
\[
   P(x,y)\ \Longleftrightarrow\ Q(x,y)\
       \Longleftrightarrow\ x\in E\ \text{and}\ \rho(x)\le\rho(y).
\]
\end{thm}
\begin{proof}
Write $I$ for the set of all labels, and $r_x(t)$ for the first stage
at which $t$ is absent, using $\infty$ above all ordinals if $t$
survives forever. Thus $r_x(t)=0$ off $T_x$, and every positive
ordinal value is a successor. For $B\subseteq I$ put
\[
        F_x(B)= I\setminus D(T_x\setminus B),
\]
using the formula of Definition~\ref{d:der} on arbitrary sets of
labels. The operator $F_x$ is monotone. Its membership tests are
Borel in $x$ and the block code for $B$, by the level count in Lemma~\ref{l:tests}. In particular
\begin{equation}\label{eq:recur}
        r_x(t)\le\beta+1\quad\Longleftrightarrow\quad
        t\in F_x(\{u:r_x(u)\le\beta\}).
\end{equation}

Two tables $P_0,L_0\subseteq I\times I$ will certify weak and strict
inequality between $r_x(t)$ and $r_y(s)$. Write
$P_0[t]=\{v:(t,v)\in P_0\}$ and
$L_0^{-1}[s]=\{u:(u,s)\in L_0\}$. Require just the implications
\begin{align}
 (t,s)\in P_0\quad&\Longrightarrow\quad
 t\notin T_x\ \text{or}\
       (s\in T_y\ \land\ t\in F_x(L_0^{-1}[s])),\label{eq:weak}\\
 (t,s)\in L_0\quad&\Longrightarrow\quad
 s\in T_y\ \land\
       (t\notin T_x\ \text{or}\ s\notin F_y(I\setminus P_0[t])).
       \label{eq:strict}
\end{align}
These are Borel requirements on the two codes. Indeed every bit of
a row, column or complement is a coordinate test, and we take only
$\lambda$ tests in all. Consequently existence of such tables with
a specified pair in either table is analytic.

\step{Soundness when the right-hand rank is an ordinal}
Induct on $r_y(s)$. For rank zero the strict table has no entry in
this column, and the weak table requires $t\notin T_x$. Suppose
$r_y(s)=\beta+1$. First consider $(t,s)\in L_0$. If
$r_x(t)>\beta$, then $t\in T_x$, and for each $v$ with
$r_y(v)\le\beta$ the induction hypothesis excludes $(t,v)$ from
$P_0$. Thus $I\setminus P_0[t]$ contains all such $v$. By monotonicity
and \eqref{eq:recur}, $s\in F_y(I\setminus P_0[t])$, contradicting
\eqref{eq:strict}. Hence $r_x(t)\le\beta$.
Now the whole column $L_0^{-1}[s]$ is contained in
$\{u:r_x(u)\le\beta\}$. Equation~\eqref{eq:weak} and monotonicity
give $r_x(t)\le\beta+1$ for every $(t,s)\in P_0$.

\step{Existence of certificates}
Take for the two tables the true comparisons $\le$ and $<$ with
the additional requirement $r_x(t)<\infty$ in both. For a weak
comparison with $r_x(t)=\alpha+1$, every $u$ with
$r_x(u)\le\alpha$ belongs to $L_0^{-1}[s]$, so
\eqref{eq:recur} proves \eqref{eq:weak}. For a strict comparison
with this same left rank, $I\setminus P_0[t]=\{v:r_y(v)\le\alpha\}$.
Since $r_y(s)>\alpha+1$, equation~\eqref{eq:recur} gives
\eqref{eq:strict}. Both verifications allow $r_y(s)=\infty$.
When the left rank is zero the explicit clauses for $t\notin T_x$
apply.

Let $o$ be the empty label. Define $P(x,y)$ by existence of tables
for $(x,y)$ with $(o,o)\in P_0$, and $Q(x,y)$ by nonexistence of
tables for $(y,x)$ with $(o,o)\in L_0$. For $x,y\in E$ the two
steps prove the equivalence since $r_x(o)=\rho(x)$.
If $y\in E$ and $x\notin E$, soundness rules out $P(x,y)$, and
the true strict comparison $r_y(o)<\infty=r_x(o)$ rules out
$Q(x,y)$. This proves the assertion on the entire required domain.
\end{proof}

Together with the boundedness assertion of \cite[Theorem 6.2.9]{DMR} this gives
another proof of Theorem~\ref{t:bound}, since $\rho$ takes values
below $\lambda^+$. The proof by records exhibits a particular
bounding tree built directly from the two closed presentations.
The stage comparison instead gives definability of the least
extinction times, which need not equal the ranks of the records.

\subsection{Two obstructions to a uniform bound}

\begin{prop}[A complete small-section locus]\label{p:complete}
There is a closed relation on $\B\times\B$ for which $E$ is
$\lambda$-coanalytic-complete under continuous reductions from $\B$.
For this relation $E_\alpha\ne E$ for every $\alpha<\lambda^+$.
\end{prop}
\begin{proof}
Put $I={}^{<\omega}\lambda$ and exhaust $I$ by the increasing sets
$I_n=\bigcup_{m\le n}{}^m b_n$. Each has cardinality less than
$\lambda$. Code subsets of $I$ by points of $\B$ using the $n$th
digit for the entire block $I_n\setminus\bigcup_{k<n}I_k$.
Fix a surjection from $\lambda$ to the possible bit patterns on
each block and a right inverse. Put $s\in T_c$ exactly when every prefix of $s$, including $s$
itself, is marked by $c$. This is a clopen test for each fixed $s$.

Use a digit bijection to identify $\B^2$ with $\B$. Give input $c$
all outputs $(y,z)$ such that $y\in[T_c]$, with $z$ arbitrary.
The relation is closed, and a nonempty section has size at least
$|\B|>\lambda$. Thus $E$ consists of the codes for well-founded trees.

If $D\subseteq\B$ is coanalytic, present its complement as the
projection of a closed set with prefix tree $T$. To $x$ assign the
code of
\[
           \{s\in I:(x\res |s|,s)\in T\}
\]
using the fixed right inverses. The entire $n$th block is determined
by $x\res n$, since we bounded the lengths as well as the entries
in $I_n$. The resulting map is continuous and reduces $D$ to $E$.

For completeness, code trees of pairs of strings in the same way.
The relation $U(c,x)$ asserting that some $z$ has every paired
prefix of $(x,z)$ in the coded tree is analytic and its sections
include every analytic subset of $\B$. The coanalytic set
$\{x:\neg U(x,x)\}$ cannot be analytic. If it were $U_c$,
substitution of $c$ would be contradictory. Hence $E$ is non-Borel
by completeness, while each $E_\alpha$ is Borel by
Lemma~\ref{l:tests}. The complement of this diagonal example is the
analytic non-Borel set used in the introduction.
\end{proof}

\begin{prop}[Unbounded ranks for partial functions]\label{p:high}
For each $\alpha<\lambda^+$ there is a closed graph of a partial
function $\B\to\B$ such that at $x=0^\omega$ the section is empty
but the empty label belongs to $S_x^\alpha$. Here the graph itself,
with constant witness $0^\omega$, supplies the closed presentation.
\end{prop}
\begin{proof}
Begin a tree $W$ at the empty string with ordinal label $\alpha$.
At a node labelled $\beta$ allow each pair $(\xi,i)$ with $\xi<\beta$
and $i<\lambda$ as a next digit, and give the child label $\xi$.
Use an injection of $\alpha\times\lambda$ into $\lambda$ to code
the digits. Strict ordinal descent precludes a branch.

Assign distinct nonzero digits $e(t)<\lambda$ to the nodes of $W$.
On the cylinder beginning with $|t|$ zeros followed by $e(t)$ put the
constant output $t$ padded by zeros. These cylinders are pairwise
disjoint. Away from $0^\omega$ the first nonzero digit and its
position decide the domain and, on the domain, the output. A point
of the closure over $0^\omega$ would have every finite output
prefix in $W$, which is impossible. The graph is therefore closed.

At $0^\omega$ the tree of labels is exactly $W$ paired with zero
witness strings. Indeed a contributing cylinder at length $m$
must come from a node of length at least $m$, and each length-$m$
node has its own cylinder. By induction on $\gamma$ every node
labelled at least $\gamma$ survives to stage $\gamma$. For the
successor step use the $\lambda$ immediate children labelled
$\gamma$ of a node labelled at least $\gamma+1$. Apply this to
the root.
\end{proof}

Here the partial function already gives a one-graph decomposition.
The high rank measures the behavior of approximations to the graph
before the input is fixed. Nevertheless the rank carries information
that is invariant under a change of presentation.

\begin{prop}[Comparison at club many cuts]\label{p:club}
Suppose a nonempty family of at most $\lambda$ presentations has the same small-section
locus $E$ on the same input space. Write $E^i_\alpha$ for their
Borel sublevels. For every $H\subseteq E$, boundedness in one
presentation is equivalent to boundedness in each presentation
and to the existence of a Borel $C$ with $H\subseteq C\subseteq E$.
For club many $\eta<\lambda^+$ the sets
$\bigcup_{\alpha<\eta} E^i_\alpha$ are equal for all $i$.
If $E$ is non-Borel, the Borel subsets of $E$, ordered by inclusion,
have cofinality $\lambda^+$.
\end{prop}
\begin{proof}
A sublevel supplies $C$. Conversely Theorem~\ref{t:bound} bounds
$C$ in every presentation. For each $\alpha<\lambda^+$ choose
$h(\alpha)<\lambda^+$ strictly above $\alpha$ and above all the
bounds obtained by comparing each $E^i_\alpha$ with each presentation.
Regularity of $\lambda^+$ permits this simultaneous choice.
The limit ordinals $\eta$ with $h[\eta]\subseteq\eta$ form a club.
Closure follows by taking suprema, and unboundedness by successively
bounding the values below the current ordinal and increasing it
strictly for $\omega$ steps. At each such cut the comparisons give
all the inclusions. A single exhaustion is cofinal by boundedness.
A cofinal family of size at most $\lambda$ would cover $E$ by at
most $\lambda$ Borel subsets, since each singleton belongs to one
of them. This would make $E$ Borel.
\end{proof}

The proof also compares these sublevels with any increasing Borel
exhaustion of length $\lambda^+$ bounding every analytic subset of
$E$. In particular the comparison concerns strict cuts, and allows
different values at individual inputs.

\Needspace{16\baselineskip}
\section{Uniformization and equivalence relations}\label{s:orbit}

A list of the points of a section gives two kinds of information.
It decides which open sets the section meets. When the sections
are equivalence classes, it also describes all the moves needed
to pass from one point to another in the same class. The second
application requires some care to make those moves invertible.

\subsection{Section maps and inverse images}

For a compatible $\lambda$-Polish presentation of $Y$, give its
closed subsets, including the empty set, the Effros structure
generated by the tests of meeting an open set.

\begin{cor}\label{c:effros}
Under the hypotheses of Theorem~\ref{a:LN}, $x\mapsto\cl(A_x)$ is
Borel for the Effros structure. If $f:X\to Y$ is Borel with fibers
of size at most $\lambda$, its range is Borel and it has a Borel
right inverse there.
\end{cor}
\begin{proof}
The closure of a section meets an open set $O$ exactly when some
defined entry in the list belongs to $O$. This is a union of at most
$\lambda$ Borel tests. For the second assertion apply
Theorem~\ref{a:LN} to the inverse graph $\{(f(x),x):x\in X\}$.
\end{proof}

Every compact metric space has size at most $2^{\aleph_0}<\lambda$,
so compact sections have a list of length $2^{\aleph_0}$. A
countable dense list follows as in the conclusion of
\cite[Theorem 6.1.15(ii)]{DMR}. To see this directly, fix for each
$n\ge1$ a cover of $Y$ by at most $\lambda$ open balls of radius
$2^{-n}$. Well-order the finite subfamilies in order type at most
$\lambda$. On the projection choose the first finite family covering
the section. Coverage is Borel by testing every entry of the list.
In each selected ball take the first listed point lying in it, or
the first point of the section if the ball misses it. Order the
finite selection by the ball indices and pad it with copies of the
first point. These choices are Borel since the possible indices
have size at most $\lambda$. Concatenating by a pairing of natural
numbers gives a dense list, as every point is within $2^{1-n}$ of
a selected point for each $n$.

Conversely, an open-hit measurable map into the closed subsets of
$Y$ has Borel membership graph. Its complement is the union, over
a basis of size at most $\lambda$, of the rectangle of inputs missing
a basic open set times that open set. Thus the closed-valued case
can also be stated entirely in terms of these hit tests.

\subsection{From partial bijections to involutions}

An enumeration of each class need not choose the same first point
in a class. To obtain an action we only need reversible moves. The
following elementary coloring argument keeps the number of moves
small even when the topology has weight much larger than $\mu$.

\begin{lem}\label{l:invol}
Let $p$ be a fixed-point-free Borel bijection between Borel subsets
of $X$ with Borel inverse. There are three Borel involutions of $X$
whose graphs together contain $\Gr(p)$ and whose nontrivial moves
are all edges of $p$ or $p^{-1}$.
\end{lem}
\begin{proof}
Join each $x$ in the domain to $p(x)$, ignoring orientation.
A vertex has at most two neighbors, given by $p$ and $p^{-1}$
where defined. First choose a proper coloring with at most $\lambda$
colors. In a well-ordered basis of size at most $\lambda$ take the first open set
containing the vertex and none of its neighbors. This exists by
the Hausdorff property and finiteness of the neighborhood. Each
color class is Borel and adjacent vertices have different colors.

Process the color classes in their well-order of length at most
$\lambda$. Within each class give every vertex the least of three
new colors not already used by an earlier neighbor. This works since
no two vertices of the current class are adjacent. At every stage
the sets of vertices already assigned each new color are unions of
at most $\lambda$ Borel pieces. Testing the two possible neighbors
is Borel, so induction gives three Borel independent sets partitioning
$X$. For each of them, say $C$, restrict $p$ to $C\cap\dom(p)$.
Its domain and range are disjoint, and the range is Borel by the
inverse test. Interchange each pair and fix all remaining vertices.
These three involutions have the asserted properties.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{a:FM}]
An action as stated has orbit relation a union of at most $\mu$
Borel graphs, with at most $\mu$ elements per class. Conversely,
given the equivalence relation $R$, let $(f_i)_{i<\mu}$ be total
Borel enumerations of its classes from Theorem~\ref{a:LN}.
For $i,j<\mu$ restrict $f_i$ to
\[
                 \{x:f_i(x)\ne x,\ f_j(f_i(x))=x\}.
\]
It is a bijection onto the analogous set with $i,j$ interchanged,
with inverse given by $f_j$. All off-diagonal pairs occur.
Lemma~\ref{l:invol} gives at most $3\cdot\mu^2=\mu$ involutions
whose graphs are contained in $R$ and cover every off-diagonal pair.
Send the generators of the free product of $\mu$ copies of
$\mathbb Z/2\mathbb Z$ to these involutions, using identities for
any spare generators. Finite words act by Borel automorphisms.
The action is jointly Borel since there are at most $\mu$ group
elements and the group is discrete. Each orbit lies in one class,
and every pair of equivalent points is realized.
\end{proof}

For uncountable $\mu$, enumerate the group in order type $\mu$,
with repetitions if necessary. The subgroups generated by the
successive proper initial segments have size at most
$\max\{\aleph_0,|\alpha|\}<\mu$ at stage $\alpha<\mu$.
Their orbit relations give an increasing union equal to $R$.
This is the hyper-$\mu$-smallness argument of
\cite[Lemma 6.1.18]{DMR}.

\subsection{Borel equivalence relations containing an analytic one}

\begin{thm}\label{t:eqhull}
If $R$ is an analytic equivalence relation on a standard
$\lambda$-Borel space and its classes have size at most $\mu$,
$1\le\mu\le\lambda$, then it is contained in a Borel equivalence
relation with the same bound on class size.
\end{thm}
\begin{proof}
For infinite $\mu$ take a Borel enlargement of $R$ from
Theorem~\ref{a:hull} and intersect it with its converse to obtain
a symmetric Borel relation $B$ containing $R$. The set reachable
from any one vertex by finite $B$-paths has size at most $\mu$,
by finite multiplication and countable union.

For finite $\mu$ the last cardinal calculation would fail. Instead,
forbid a connected configuration on $\mu+1$ distinct vertices in the
undirected graph of a proposed superrelation. We check the hypothesis
of the first reflection theorem \cite[Theorem 6.2.11]{DMR} on the
complement. Work in a $\lambda$-Polish presentation of $X$ and
consider the property of $D\subseteq X^2$ that the undirected graph
of $X^2\setminus D$ admits no such configuration. For any coanalytic
family of sets $D$ the parameters for failure form an analytic set.
Indeed, one can quantify over $\mu+1$ distinct vertices, a spanning
tree on them and an orientation for each edge, and require membership
of the oriented edges in the analytic complement. The finite
conjunction and projection preserve analyticity. Thus the property
is coanalytic on coanalytic sets. It holds for $X^2\setminus R$.
Reflection gives a Borel subset of that complement still having the
property. Complement back and intersect with the converse to obtain
a symmetric Borel $B$ containing $R$. Every component has size at
most $\mu$, since from a larger component one could grow a connected
set one adjacent vertex at a time until reaching $\mu+1$ vertices.

In both cases $B$ contains the diagonal. By Theorem~\ref{a:LN}
it is a union of at most $\mu$ partial Borel graphs. Composing
the partial functions along finite words gives Borel maps on Borel
domains. The union of their graphs, including the empty word,
is Borel since there are at most $\lambda$ words. This is precisely
the equivalence relation of finite reachability and has the required
bound.
\end{proof}

\section{Ranked witnesses and the scope of the bound}\label{s:witness}

A small section is a bound on the number of outputs. In applications
to existential definitions one also encounters an ordinal bound on
the witnesses certifying an output. It is useful to isolate the step
at which the latter bound enters. The finite disclosure times in the
proof of Theorem~\ref{t:bound} are related to the histories used in
\cite[Lemma 10.1]{PS}. Here they are assigned to a whole family
of potential splittings. No large cardinal assumption is used.

Give \({}^{\lambda}2\) the topology generated by restrictions to
initial segments of length less than $\lambda$. Splitting into
intervals at the cardinals $b_n$ identifies the space with a countable
product of discrete spaces of size less than $\lambda$, hence with
a closed subspace of $\B$. Put $\theta=\lambda^+$ and let $H_\theta$
consist of sets of hereditary cardinality less than $\theta$.

\begin{defn}[Witness stages]\label{d:stages}
Fix $p\in H_\theta$ and a bounded formula $\psi$. For subsets
$x,y$ of $\lambda$ put
\[
        R(x,y)\quad\Longleftrightarrow\quad
            (\exists w)\ \psi(x,y,p,\lambda,w).
\]
For $\alpha<\theta$, let $R_\alpha(x,y)$ require a transitive set
$M$ of size at most $\lambda$ containing $x,y,p,\lambda,w$ as
elements for some $w$, satisfying $\psi(x,y,p,\lambda,w)$, and
admitting a map $r:M\to\alpha$ with $r(a)<r(b)$ whenever $a\in b$
in $M$.
\end{defn}

\begin{cor}\label{c:witness}
Each $R_\alpha$ is analytic and $R=\bigcup_{\alpha<\theta}R_\alpha$.
If $|R_x|\le\mu$ for all $x$, where $1\le\mu\le\lambda$, then for
each fixed $\alpha<\theta$ one family of at most $\mu$ disjoint
partial Borel graphs with Borel domains covers $R_\alpha$ at every
input. Each Borel subrelation of $R_\alpha$ admits an exact such
decomposition.
\end{cor}
\begin{proof}
For $\alpha=0$ the stage is empty. Otherwise code a domain
$D\subseteq\lambda$, a binary relation on $D$, the designated
positions for the five parameters and a ranking into $\alpha$.
All the graphs to be coded have at most $\lambda$ potential entries,
so use the block coding of Section~\ref{s:codes}. For fixed positions,
truth of a fixed first-order formula in the coded structure is Borel
by induction, with at most $\lambda$ tests for each quantifier.
Variable positions are handled by taking the union over their
possible values.

Require extensionality, the given matrix, and a total ranking strictly
increasing on membership edges. To ensure that the collapse has
the intended parameters, include an injective placement into $D$ of
the transitive closure of $\{p,\lambda\}$. Require that the
predecessors of each placed element are exactly the images of its
members and use its designated positions for $p,\lambda$. Prescribe
the predecessors of the positions for $x,y$ to be precisely the
placed ordinals indicated by their bits. Positions for equal sets
may coincide. These are Borel tests on the codes and inputs.
The ranking gives well-foundedness. The extensional collapse
identifies the placed sets by induction and recovers $x,y$.
Conversely a transitive witness provides all the data. Projecting
the codes gives analyticity by Lemma~\ref{l:array}.

Bounded absoluteness gives $R_\alpha\subseteq R$. Given an actual
witness to $R(x,y)$ take a sufficiently large regular $\chi$ and
an elementary substructure of $H_\chi$ of size $\lambda$ containing
the witness and containing the transitive closure of
$\{x,y,p,\lambda\}$ pointwise. Collapse this structure. The inputs
are fixed and the image of the witness satisfies the matrix.
The membership ranks in the collapse are bounded below $\theta$
by well-founded induction and regularity of $\theta$. Thus some
$\alpha<\theta$ suffices for this pair. Apply Theorem~\ref{a:hull}
to each fixed stage, and Theorem~\ref{a:LN} to any Borel subrelation.
\end{proof}

For example, use a fixed pairing in the parameter to let $x$ code
a binary relation on $\lambda$. Require $y=\varnothing$ and let $w$
supply an ordinal and an isomorphism of the relation onto that ordinal.
The checks on supplied data are bounded. Each section has size at
most one, yet the order types of the well-orders exhaust
$[\lambda,\lambda^+)$. A transitive witness containing the indicated
ordinal has to rank all its predecessors. The witness stages are
therefore unbounded in $\lambda^+$ even in an example with a single
constant function covering all outputs. In particular one cannot
apply Borel closure under $\lambda$ unions to the full sequence
of witness stages.

\subsection{How small can a presentation rank be?}

Theorem~\ref{t:norm} compares the precise deletion stages within one
presentation. Proposition~\ref{p:club} compares different presentations
at club many cuts. The next proposition shows that even optimal choices of witnesses cannot give a uniform bound across all closed graphs. For a Borel
$A\subseteq\B^2$ with sections of size at most $\lambda$, fix the
thresholds of Definition~\ref{d:der} and put
\[
 d(A)=\min_F\,\sup_{x\in\B}\rho_F(x),
\]
where $F$ ranges over closed presentations of $A$ and $\rho_F$ uses
the actual prefix tree of $F$. Theorem~\ref{t:bound} gives
$d(A)<\lambda^+$. A section of size $\lambda$ forces $d(A)\ge2$,
since removal of the root at the first step bounds the number of
outputs by $\kappa_n^\omega<\lambda$ for some $n$.

\begin{prop}\label{p:optimal}
The values $d(A)$ for closed graphs of partial functions on $\B$
are unbounded in $\lambda^+$. In fact, for each $\gamma<\lambda^+$
there is $1\le g(\gamma)<\lambda^+$ such that every closed
$A\subseteq\B^2$ with sections of size at most $\lambda$ and
$d(A)\le\gamma$ has projection in $\lambda$-$\Sigma^0_{g(\gamma)}$.
\end{prop}
\begin{proof}
We first bound the complexity of the projection. Choose a closed
presentation $F$ attaining the minimum. Work directly on $\B$ in
both coordinates, so that no change of Borel codes is needed.
In counting complexity we may take the supremum of at most $\lambda$
previous bounds and add a finite number of levels for a fixed finite
sequence of complements, unions and intersections of size at most
$\lambda$. This stays below $\lambda^+$ by regularity.

For each $\alpha\le\gamma$ the tests $t\in S_x^\alpha$ have a common
Borel bound independent of $F$ and $t$. Indeed the initial tests are
clopen, the successor calculation in Lemma~\ref{l:tests} has fixed
finite depth, and a limit requires a single intersection.
Take the supremum of these bounds. Starting there, the induction
in Lemma~\ref{l:list} gives a bound for each position $\beta<\lambda$,
uniform in the initial segment being tested. Taking one more supremum
covers every position used in Proposition~\ref{p:list}.

Run that construction with $H=\B$ and stages $\alpha<\gamma$.
Before removing repeated values, each candidate $f$ has domain and
cylinder preimages of uniformly bounded complexity. Indeed at each length
existence and compatibility of the selected strings are unions over at
most $\lambda$ strings or pairs of strings, followed by a countable
intersection over the lengths. Membership in the output space is
automatic.
Writing $T_A$ for the prefix tree of $A$, closedness gives
\[
 \{x\in\operatorname{dom} f:(x,f(x))\in A\}
 =\bigcap_{m<\omega}\ \bigcup_{\substack{(s,u)\in T_A\\|s|=|u|=m}}
 \{x\in\operatorname{dom} f:x\upharpoonright m=s,\
                       f(x)\upharpoonright m=u\}.
\]
Taking the union over at most $\lambda$ candidates gives the projection.
Every bound used here depends only on $\gamma$ with the thresholds
fixed, so we can take the least suitable level as $g(\gamma)$.

Now $|\B|>\lambda$ by K\"onig's theorem. By
\cite[Theorem 4.2.2]{DMR} choose a Borel $D\subseteq\B$ outside
$\lambda$-$\Sigma^0_{g(\gamma)}$. By \cite[Corollary 5.3.9]{DMR}
there is a continuous injection $\varphi:C\to\B$ from a closed
$C\subseteq\B$ onto $D$. Interchanging coordinates in its closed
graph gives the closed graph of the partial function $\varphi^{-1}$.
Its projection is $D$, so its minimum rank exceeds $\gamma$.
\end{proof}

In Proposition~\ref{p:high} the particular graph has a second
presentation in which a witness names the cylinder in its first
digit. Each cylinder then has a fixed output, so every label of
positive length is removed at the first step. This presentation
is closed because a fixed first witness digit specifies a clopen
cylinder and its constant output. Thus $d(A)\le2$ for those graphs,
regardless of the starting ordinal. The example explains why high
ranks of the original prefix trees alone do not prove Proposition~\ref{p:optimal}.

\end{document}